\documentclass[10pt,a4paper]{amsart}
\usepackage[a4paper,textwidth=154mm,textheight=236mm,centering,headheight=14pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,booktabs,microtype,xcolor}
\definecolor{ink}{RGB}{23,62,91}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink,bookmarksnumbered=true,
 pdfauthor={Khai-Hoan Nguyen-Dang},
 pdftitle={Irreducibility of the derivatives of geometric sums}]{hyperref}
\newtheorem{mainthm}{Theorem}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\numberwithin{equation}{section}
\DeclareMathOperator{\Res}{Res}
\DeclareMathOperator{\disc}{disc}
\DeclareMathOperator{\rad}{rad}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\F}{\mathbb F}
\allowdisplaybreaks[1]
\hypersetup{bookmarksdepth=2}
\makeatletter
\renewcommand\subsection{\@startsection{subsection}{2}{\z@}%
  {1.05\linespacing\@plus.3\linespacing\@minus.2\linespacing}%
  {.3\linespacing}{\normalfont\bfseries\raggedright}}
\makeatother
\newcommand{\stephead}[1]{\subsubsection*{#1}}
\newcommand{\casehead}[1]{\par\smallskip\noindent\textit{#1}\enspace\ignorespaces}
\title[Derivatives of geometric sums]{Irreducibility of the derivatives of geometric sums}
\author{Khai-Hoan Nguyen-Dang}
\address{Morningside Center of Mathematics, Academy of Mathematics and Systems Science,
Chinese Academy of Sciences, Beijing, China}
\date{}
\begin{document}
\begin{abstract}
For $1\le k<n$ the $k$th derivative of $1+X+\cdots+X^n$ is
irreducible over $\Q$.  Equivalently, the first $m+1$ terms of $(1+X)^N$ form an irreducible polynomial whenever $1\le m\le N-2$. For $2m\le N$ a putative factor restricts the prime exponents in all the integers from $N-m$ to $N$. For large $m$ we average a height estimate over successive triples and deduce that many of these integers have no prime factor exceeding $m$. For $2m>N$ we estimate the resultant of a factor and its complement by counting pairs of roots in the same residue class. Auxiliary resultants with roots of unity bound the contributions of many primes at once. Both arguments end with finite computations. 
\end{abstract}
\maketitle

\section{Introduction}

It is well-known that the polynomial $G_n(X)=1+X+\cdots+X^n$ has one irreducible factor
over $\Q$ for each divisor of $n+1$ greater than one. What remains
of this factorization after differentiation? At the 1986 West
Coast Number Theory Conference in Tucson, Filaseta asked whether
$G_n'$ is irreducible for every $n\ge2$, or at least for almost
all $n$ \cite[Problem 86:05]{WC}. Lam extended the question to
all higher derivatives of positive degree \cite[\S1]{Bor},
\cite[Conjectures 1 and 2]{BFLT}. We prove both conjectures.

\begin{mainthm}\label{main}
For all integers $n\ge2$ and $1\le k<n$, the polynomial $G_n^{(k)}$
is irreducible over $\Q$. Equivalently, for $N\ge3$ and
$1\le m\le N-2$, the polynomial
\[
 B_{N,m}(X)=\sum_{j=0}^m\binom NjX^j
\]
is irreducible over $\Q$.
\end{mainthm}

Throughout the paper we pass between the degree $m$ of the derivative
and its order $k$ by setting $N=n+1$ and $m+k=N-1$. The change
of variables is
\begin{equation}\label{fractional}
 B_{N,m}(X)=(1+X)^m\,\frac1{k!}\,
 G_n^{(k)}\!\left(\frac{X}{1+X}\right).
\end{equation}
This transformation preserves factor degrees, as we check
in Section~\ref{sec:two}. The cutoff at $N-2$ is essential to a
uniform statement. The next truncation is
$(1+X)^N-X^N$, which is irreducible precisely when $N$ is prime.

\subsection{Earlier results}
Filaseta observed that the first derivative is irreducible when
$n+1$ is prime or $n$ is a prime power \cite[p.~121]{BFLT}.
Borisov \cite{Bor} proved the case of squarefree $n+1$ in his study
of polynomials associated with the $abc$ problem.
Borisov, Filaseta, Lam and Trifonov \cite[Theorems~1--3 and
p.~122]{BFLT} proved that for each fixed degree $m=n-k$ there are
only finitely many exceptions. For fixed order $k$ they showed
that the number of exceptions with $n\le t$ is
$O_k(t\log\log t/\log t)$, with the stronger bound
$O_\varepsilon(t^{1/3+\varepsilon})$ for $k=1$. They asked whether
one could save a power of $t$ independent of $k$.
Theorem~\ref{main} gives zero exceptions for $n>k$.

The binomial question arose independently at MSRI in 2004 in
connection with Scherbak's work on Schubert calculus
\cite[Conjecture~3]{Scherbak}, \cite[\S1]{FKP}. Filaseta, Kumchev and
Pasechnik \cite[Theorems 1--3]{FKP} studied a more general class of
polynomials. For this class they proved an effective result for each
fixed degree $m\ge3$ and a bound of $O_\varepsilon(X^{23/18+\varepsilon})$ for the
number of exceptional pairs with $N\le X$. Dubickas and \v Siurys
\cite[p.~45]{DS} proved irreducibility for $m\le6$.

In the range $2m\le N$, Khanduja, Khassa and Laishram
\cite[p.~300]{KKL} proved irreducibility for $N<(m+1)^3$.
Jakhar and Sangwan \cite[p.~143]{JS} reached $N<(m+1)^{e+1}$
for fixed $e$ and sufficiently large $m$ with least prime divisor
greater than $e$. Laishram and Yadav \cite[p.~1663]{LY} treated
$N<(m+1)^{10}$ for all $m$ in this range, and higher powers under
a lower bound on $m$. When $m\ge1000$ we reduce every short
truncation to their tenth-power range.

\subsection{Common roots}
Scherbak \cite[\S6.1, Conjecture~3]{Scherbak} asked whether two
different proper truncations of a fixed binomial expansion have
disjoint sets of roots. We record the elementary consequence of
Theorem~\ref{main} that also allows the two exponents to vary.

\begin{corollary}\label{commonroots}
Distinct pairs $(n,k)$ with $1\le k<n$ give derivatives $G_n^{(k)}$
with no common root. For distinct pairs $(N,m)$ and $(N',m')$ with
$1\le m<N$ and $1\le m'<N'$, the greatest common divisor of
$B_{N,m}$ and $B_{N',m'}$, normalized to constant term one, is
\[
 \begin{cases}
 (1+X)^h-X^h,&m=N-1,\ m'=N'-1,\quad h=\gcd(N,N'),\\
 1,&\text{otherwise}.
 \end{cases}
\]
\end{corollary}
\begin{proof}
Two irreducible polynomials with constant term one and a common root
coincide. The degree and linear coefficient of $G_n^{(k)}/k!$ are
$n-k$ and $k+1$, and those of $B_{N,m}$ are $m$ and $N$.
Thus the assertion follows for derivatives and for truncations
in the range of Theorem~\ref{main}. It remains to consider pairs for which at least
one truncation has degree one less than its exponent. If $B_{N,m}(x)=0$ and $m\le N-2$, then
$|1+1/x|>1$ by Section~\ref{sec:two}. For $m=N-1$ the values of
$1+1/x$ are precisely the nontrivial $N$th roots of unity, each
occurring once. Their intersection for $N,N'$ gives the formula.
\end{proof}

\subsection{Outline of the proof}
A proper factor may be replaced by its complement, so we look for
a factor of degree $1\le d\le m/2$. The two descriptions of our
polynomial lead to different intervals of consecutive integers.

\stephead{Short truncations}
When $2m\le N$ we consider $N-i$ for $0\le i\le m$. A prime
$p>m$ dividing $N-i$ exactly once forces
\[
 i=d\qquad\text{or}\qquad i=m-d.
\]
A higher exponent allows more choices. The crucial point is that
the same $d$ must work at every index. Consequently, in many
triples of successive entries, every large prime occurs at least
twice and those dividing the middle entry occur to still higher
powers. Lemma~\ref{gs-h} bounds the logarithm of that entry by a
sum over the small primes dividing the triple, each counted only
once. On averaging we obtain a first bound on $N$. This limits the
exponent of any prime above $m$. At many indices even the least
admissible exponent exceeds this limit. The corresponding entries
have only small prime factors, and their product gives a much
stronger bound on $N$.

\stephead{Long truncations}
When $2m>N$ we use $N-k,\ldots,N$. The reciprocal of
$G_{N-1}^{(k)}/k!$ is the quotient on dividing $X^N$ by $(X-1)^{k+1}$.
The remainder yields an identity for the resultant of a factor with
its complement. Following the local approach of
\cite[\S\S3--5]{BFLT}, we compare a lower bound at infinity with
an upper bound obtained by counting pairs of roots in the same
residue class. Roots reducing to roots of unity require particular
care. By grouping the primes according to a common multiple $j$ of
the relevant orders, we can bound their total contribution by
one resultant with $X^j-1$. For $k=1$ we also use a congruence
on the first coefficient of a power series.

\stephead{Organization}
Section~\ref{sec:tools} gives the factor-degree restriction and
states two estimates for integers. Section~\ref{sec:height} applies
them to short truncations. We prove the estimates in
Appendix~\ref{sec:descent} from the spectral height inequality
of OpenAI \cite[Corollary~3.5]{Spectral}. Sections~\ref{sec:long} and~\ref{sec:complete}
treat long truncations independently of this estimate. They can be
read directly after Section~\ref{sec:two}. The programs, certificates and Lean
formalization are available in \cite{Programs}.

\section*{Computations and formal verification}
The \href{https://github.com/KhaiHoanMath/geometric-sums-lean/tree/44d66d03096c784bfa1d914a278c0e5f1879b82e/verification/paper}{computational supplement}
\cite{Programs} contains the searches in Sections~\ref{sec:height}
and~\ref{sec:complete}, together with their data and certificates.
All bounds used in the searches are checked by integer or rational
arithmetic. The supplement includes an independent enumeration of
the $824$ final cases for short truncations and direct factorization
over the integers for $N\le250$.

Both formulations of Theorem~\ref{main} have also been proved in
Lean. The \href{https://github.com/KhaiHoanMath/geometric-sums-lean/blob/44d66d03096c784bfa1d914a278c0e5f1879b82e/verification/Standalone.lean}{statements}
are written out as polynomial sums over $\Q$.
The \href{https://github.com/KhaiHoanMath/geometric-sums-lean/blob/44d66d03096c784bfa1d914a278c0e5f1879b82e/GeometricSums/TheoremA.lean}{formal proof}
uses a cyclic height bound from \cite{Cyclic}. For the points needed
here, Corollary~3.5 of \cite{Spectral} gives a sharper constant.
The companion note \emph{The height estimate in the Lean proof}
derives the weaker estimate from the formal spectral theorem and
shows how it also suffices here. The two proofs use different
finite reductions. Lean checks its own certificates and the
coverage of the searches without assuming any output of the
external programs.
The \href{https://github.com/KhaiHoanMath/geometric-sums-lean/blob/44d66d03096c784bfa1d914a278c0e5f1879b82e/RESULTS.md}{proof guide}
describes the reductions and the
\href{https://github.com/KhaiHoanMath/geometric-sums-lean/blob/44d66d03096c784bfa1d914a278c0e5f1879b82e/verification/Checked.md}{verification record}
records the axiom audit. Both statements use only propositional
extensionality, classical choice and quotient soundness.

\section{Factor degrees and height estimates}\label{sec:tools}

\subsection{Two models and a restriction on factor degrees}\label{sec:two}
Throughout, $1\le m\le N-2$ and $k=N-m-1$ unless otherwise
specified. Set $M=\binom{N-1}k$. All logarithms are natural unless a base is indicated.
Let $P$ be the monic reciprocal of $G_{N-1}^{(k)}/k!$. Then
\begin{equation}\label{basicW}
 P(X)=\sum_{i=0}^m\binom{N-1-i}k X^i,\qquad
 W(X)=(X-1)^{k+1}P(X)
     =X^N-\sum_{j=0}^k\binom Nj(X-1)^j .
\end{equation}
Indeed, dividing $X^N$ by $(X-1)^{k+1}$ gives the quotient $P$
by expansion at infinity and the remainder by Taylor expansion at $1$.
Expanding $W(1+X)$ now gives
\begin{equation}\label{equiv}
 F(X)=F_{N,m}(X):=P(1+X)=X^mB_{N,m}(1/X).
\end{equation}
Reversing \eqref{equiv} gives \eqref{fractional}, as in
\cite[\S1]{sg-FM}. Translation and reversal preserve irreducibility
here, since $P(0)=M$ and $P(1)=\binom N{k+1}$ are nonzero.
By Gauss's lemma it suffices to exclude monic integral factors of
$P$ or $F$ of degrees $1\le d\le m/2$. Direct differentiation gives
\begin{equation}\label{upper-id}
 XW'-NW=NM(X-1)^k,\qquad P(0)=M,\qquad P(1)=\binom N{k+1}.
\end{equation}
At a root $\alpha$ of $P$ this gives
$\alpha(\alpha-1)P'(\alpha)=NM$, so all roots are simple.
We also have $|\alpha|>1$ for every root of $P$.
Indeed, the coefficients of $P$ strictly decrease, so in $(1-X)P$
all nonconstant coefficients are negative and sum to $-M$.
A zero in the closed unit disk would force equality in the triangle
inequality and hence $X=1$, where $P(1)>0$.

\stephead{The two residue classes}
We use $v_p(p)=1$ on algebraic extensions of $\Q_p$ unless another
normalization is specified, and $p^e\parallel u$ means $v_p(u)=e>0$.
By a cluster at a residue class we mean the roots reducing to that class.
The slopes of the lower Newton polygon are the negatives of the
root valuations, counted with horizontal multiplicity. In particular,
over an unramified extension of $\Q_p$ the length of an edge of
slope $a/b$ in lowest terms is divisible by $b$, since the vertices
have integral coordinates. We use this observation again in
Section~\ref{sec:long}. For valuations in local fields see
\cite[Chs.~I--II]{Serre}.

The endpoint restrictions below occur in \cite[Lemma~1]{FKP}.
For the interior indices compare the two slopes in
\cite[Proposition~2.2]{KKL}. We shall use all indices at once.

\begin{lemma}\label{two}
Suppose $F$ has a factor of degree $d$ over $\Q$ and $p^e\parallel N-i$
with $p>m$ and $0\le i\le m$. Then there are integers $b,c$ with
\begin{equation}\label{rule}
 b+c=d,\quad 0\le b\le i,\quad 0\le c\le m-i,\quad
 i\mid eb,\quad m-i\mid ec,
\end{equation}
omitting a condition with zero divisor. In particular if $0<d<m$
and $e=1$ then $i\in\{d,m-d\}$.
\end{lemma}
\begin{proof}
Because $p>m$, each $\binom Tj$ for $0\le j\le m$ has
$p$-integral coefficients. Substituting $N\equiv i\pmod{p^e}$
gives $F(X)\equiv X^{m-i}(1+X)^i\pmod{p^e}$. All roots are integral,
so precisely $i$ reduce to $-1$ and $m-i$ to $0$. For either center
$a$ with a nonempty cluster of size $h$, one has $v_p(F(a))=e$.
Indeed, the numerator of the corresponding binomial coefficient
$F(-1)=\binom{N-1}m$ or $F(0)=\binom Nm$ contains $N-i$ and no other
multiple of $p$. In $F(a+T)$ the coefficient of $T^h$ is a unit
and all lower coefficients are divisible by $p^e$. At a root with
$v_p(T)>0$ only the constant and the degree-$h$ terms can have
least valuation. Hence $h v_p(T)=e$.

Let $g$ be a monic rational factor of degree $d$, and let $b,c$ count
its roots reducing to $-1,0$, respectively. Then $b+c=d$ and
$v_p(g(-1))=eb/i$, $v_p(g(0))=ec/(m-i)$ whenever the respective
denominators are nonzero. Both valuations are integers. This proves
\eqref{rule}. For $e=1$ a proper nonconstant factor must select exactly
one whole cluster.
\end{proof}

\subsection{Two estimates for integers}\label{sec:integer}
The force of Lemma~\ref{two} lies in its simultaneous application
to all the entries $N-i$. We shall use the following two estimates,
proved in Appendix~\ref{sec:descent}. In the first, we count a prime $p\le m$
only once if it divides any of the three integers
$n-1,n,n+1$. This feature makes it possible to sum the inequality
over overlapping triples.

\begin{lemma}[Three consecutive integers]\label{gs-h}
Let $m,f\ge3$ and $n>1$ be integers. Suppose that at primes $p>m$
every positive valuation of $n$ is at least $f$, and every positive
valuation of $n^2-1$ is at least two. Then
\begin{equation}\label{gs-height}
 2\gamma_f\log n<\log24+
 \sum_{\substack{p\le m\\p\mid n(n^2-1)}}\log p,\qquad
 \gamma_f=\frac{131-\lceil590/f^2\rceil}{1000}.
\end{equation}
\end{lemma}

For example, when $f=3$ the coefficient of $\log n$ is $.130$.
It rises to $.250$ for $f=10$. In small degrees there may be no
suitable triple. The second estimate then uses two entries separated
by a distance at most $m$, after division by their common divisor.

\begin{lemma}[Two coprime integers]\label{heightpair}
Let $m\ge3$ and let $U>V>0$ be coprime integers such that
$H=U-V\le m$. Suppose every prime $p>m$
dividing $UV$ has exponent at least $q$. Take
\[
 (q,\alpha)=(7,.208)\quad\text{or}\quad(11,.222).
\]
With $\Theta=\sum_{p\le m,\ p\mid UVH}\log p$ we have
\begin{equation}\label{pairsharp}
 (2\alpha-\tfrac13)\log U
 \le \log2+\tfrac12\log3+
      \alpha\log(U/V)+(\tfrac12+\alpha)\Theta .
\end{equation}
\end{lemma}

In both cases we shall associate to the integers an algebraic
number $x$ which is close to $1$ or to $-1$ at the primes of
interest. In the first case we arrange $x-x^{-1}=2\mathrm i n$.
In the second we take $x=(\sqrt U+\sqrt V)/(\sqrt U-\sqrt V)$,
so that the two signs detect the prime factors of $U$ and $V$
separately.

\section{Short truncations}\label{sec:height}
Suppose $2m\le N$. By Dubickas and \v Siurys \cite[p.~45]{DS}
we may assume $m\ge7$.
Write $n_i=N-i$ for $0\le i\le m$. Fix a possible factor degree
$1\le d\le m/2$. Let $e_i$ be the least positive $e$ allowed by
\eqref{rule}, recording $65$ whenever the minimum exceeds $64$.
Then $v_p(n_i)\ge e_i$ whenever
$p>m$ divides $n_i$, and $e_i=1$ precisely for $i=d,m-d$.
Call $i$ good if $e_i\ge2$. Thus Lemma~\ref{gs-h} applies with
$f=e_i$ at each interior index $i$ with $e_i\ge3$
and both neighbors good.

The argument has two stages. Averaging the height bounds gives a
first bound on $N$, which limits the possible prime exponents. At
many indices even the minimum $e_i$ is then too large, leaving only
prime factors at most $m$. We call such integers $m$-smooth.
Their product will give a stronger bound on $N$.

\stephead{Distributing the small primes}
For a nonempty $I\subseteq\{0,\ldots,m\}$ assign each prime $p\le m$
to one index $h=h(p)\in I$ maximizing $v_p(n_h)$. Since $n_h-n_i=i-h$,
\begin{equation}\label{assign}
 i\in I,\quad i\ne h \quad\Longrightarrow\quad
 v_p(n_i)\le v_p(i-h).
\end{equation}
The $m$-smooth part of an integer is its largest $m$-smooth
divisor. The product of these parts over the unassigned entries
in $I$ divides $m!$. Indeed for each $p$ its valuation
is at most $v_p(h!(m-h)!)\le v_p(m!)$.
If $m$ is even and $I$ consists of odd indices, the same product
divides $2^{m/2-1}(m/2-1)!$, since the distances from $h$ to all other
odd indices in $[0,m]$ have product $2^{m/2-1}u!v!$ with
$u+v=m/2-1$.

\subsection{Degrees at least one thousand}\label{sec:large}
Let $m\ge1000$. By Laishram and Yadav \cite[p.~1663]{LY} it suffices
to prove $N<(m+1)^{10}$. Put $b=\gcd(m,d)$ and $q=m/b$. Thus $q$
is the denominator of $d/m$ in lowest terms.

\stephead{Counting indices}
For $1\le i<m$ and an integer $1\le E\le64$, the condition $e_i\le E$
is equivalent to the existence of integers $1\le e\le E$ and
$0\le u,v\le e$ such that
\[
 ed=ui+v(m-i),\qquad e\mid ui,\qquad e\mid v(m-i).
\]
Indeed, $ui/e$ and $v(m-i)/e$ are just the two root counts
in \eqref{rule}. If $u=v$, then $u/e=d/m$ and $di/m$ is integral.
Hence $q\mid e$ and $q\mid i$.

For $u\ne v$ there are two useful ways to count. First,
$b\mid(u-v)i$, so the reduced denominator of $i/b$ is at most $E$.
There are $q\varphi(j)$ fractions of reduced denominator $j$ in
$[0,q)$, where $\varphi$ is Euler's totient. Second, $ed/m$ lies
strictly between $u$ and $v$. Splitting the $e+1$ integers
$0,\ldots,e$ at $ed/m$ gives at most
$\lfloor(e+1)^2/4\rfloor$ unordered pairs. Each ordered pair
determines at most one $i$. Consequently
\begin{equation}\label{eq:admissible-count}
 \#\{1\le i<m:e_i\le E\}
 \le \mathbf1_{q\le E}\frac m q+
       \min\{q\Phi(E),J(E)\},
\end{equation}
where
\[
 \Phi(E)=\sum_{j=1}^E\varphi(j),\qquad
 J(E)=2\sum_{e=1}^E\left\lfloor\frac{(e+1)^2}4\right\rfloor .
\]
The first count is effective for small $q$, the second uniformly in $q$.

\stephead{Averaging over triples}
Let $C$ be the set of interior indices with $e_i\ge3$ and
$e_{i-1},e_{i+1}\ge2$. For $f\ge3$ let $s_f$ count the $i\in C$
with $e_i\ge f$. There are $m-1$ interior indices and at most
four neighbors of $d,m-d$ to discard. Thus $s_f$ is at least
$m-5$ minus the right side of \eqref{eq:admissible-count} at
$E=f-1$. For $E=2,4,9$ the values of $\Phi$ are $2,6,28$ and those
of $J$ are $6,26,190$. This gives the following lower bounds.
\[
\begin{array}{c|ccc|c}
 q&s_3/m&s_5/m&s_{10}/m&m^{-1}\sum_{i\in C}2\gamma_{e_i}\\ \hline
 2&.491&.483&.439&.120\\
 3,4&.989&.637&.549&.201\\
 q\ge5&.989&.969&.605&.231
\end{array}
\]
For the last column use
$\sum_{i\in C}2\gamma_{e_i}\ge .130s_3+.084s_5+.036s_{10}$.

Write $\theta(t)=\sum_{p\le t}\log p$ and let $\pi(t)$ count primes
up to $t$. We use the bounds
\[
 \theta(t)\le1.001t,\qquad
 \pi(t)\le\frac{t}{\log t}\left(1+\frac{1.2762}{\log t}\right)
 \quad(t>1)
\]
from \cite[proof of Proposition~4.4 and (5.3)]{upperDus}.
A given prime $p$ divides at most $\lfloor m/p\rfloor+1$ entries.
By Legendre's formula, retaining also the contribution of $4$,
\[
 \sum_{p\le m}(\lfloor m/p\rfloor+1)\log p
 \le\log(m!)-\lfloor m/4\rfloor\log2+\theta(m)<m\log m,
\]
where $\log(m!)\le(m+1)\log m-m+1$.

Each entry occurs in at most three triples. If $q=2$ then $d=m/2$
and each even index has $e_i\le2$ by taking half of each cluster.
Thus all centers are odd, $|C|\le m/2$, and each entry occurs in
at most two triples. Summing \eqref{gs-height} gives
\[
 \frac{\log(N-m)}m\sum_{i\in C}2\gamma_{e_i}<
 \begin{cases}
  \tfrac12\log24+2\log m,&q=2,\\
  \log24+3\log m,&q\ge3.
 \end{cases}
\]
Since $\log24/\log1000<.461$, the table gives
$N-m<m^{19}$ for $q\le4$ and $N-m<m^{15}$ for $q\ge5$.

\stephead{The smooth entries}
If $N-m<m^h$ with $h\ge2$, then $N<(m+1)^h$, so a prime exceeding
$m$ can occur only to an exponent at most $h-1$.
Applying \eqref{eq:admissible-count} again, now with
$\Phi(18)=102$, $\Phi(14)=64$ and $J(14)=616$, bounds the number
of nonsmooth interior entries by
\[
 \begin{cases}
 m/q+102q,&2\le q\le4,\\
 m/q+64q,&5\le q\le9,\\
 m/q+616,&q\ge10 .
 \end{cases}
\]
Each bound is at most $.716m$. In the first two rows this follows
by convexity in $q$ and evaluation at the endpoints, using $m\ge1000$.
Since $\pi(m)<.172m$, more than $.11m$ smooth interior entries
remain after the assignment of small primes in \eqref{assign}.
Their product divides $m!$, and hence
\[
 (N-m)^{.11m}<m^m.
\]
Thus $N-m<m^{10}$, which gives $N<(m+1)^{10}$ as required.

\subsection{Degrees seven through twelve}

For $7\le m\le12$ we first prove $N<2^{94}$ by applying
Lemma~\ref{heightpair} to the entries $N-j,N-m+j$ after
removing their gcd. Choose $j$ as follows, with $j=0$ elsewhere.
\[
\begin{array}{c|ccccc}
 (m,d)&(8,2),(8,4)&(9,3)&(10,2),(10,5)&(10,4)&
 (12,2),(12,3),(12,4),(12,6)\\ \hline
 j&1&2&1&3&1
\end{array}
\]
At both $N-j$ and $N-m+j$, every prime $p>m$ occurs to an
exponent divisible by $r=m-j$. Indeed, for $j=0$ we have
$\gcd(m,d)=1$. Otherwise in Lemma~\ref{two} the contribution from
the cluster of size $r$ belongs to $\{d-j,\ldots,d\}$.
Each of these numbers is coprime to $r$, including the case $r=9$.
Thus $r\ge7$ when $m\le10$ and $r\ge11$ when $m\ge11$.

Suppose $N\ge2^{94}$. Divide the two entries by their greatest
common divisor, at most $12$, to obtain coprime integers
$U>V$, $H=U-V\le m$, with $U>2^{90}$, $\log(U/V)<.001$.
Indeed the gcd divides $m-2j$, so it removes no prime exceeding
$m$.
Use Lemma~\ref{heightpair} with $q$ there equal to $7$ for
$m\le10$ and $11$ otherwise. Take $\alpha=.208$ and $.222$,
respectively. By \eqref{pairsharp},
\[
 (2\alpha-1/3)\log U\le
 \log2+(\tfrac12+\alpha)\theta(m)
 +\tfrac12\log3+.001\alpha .
\]
Here $\theta(m)=\sum_{p\le m}\log p$ equals $\log210$ or
$\log2310$ in the two cases. The resulting upper bounds for
$\log_2 U$ are $87.76$ and $89.10$, respectively, a contradiction.

\subsection{The finite search}
The computation \cite{Programs} alternates height bounds and
smoothness tests before enumerating the remaining cases. We record
the slightly looser bounds used by the programs so that the counts
are reproducible. We allow $9\log2$ in place of $\log24$ in
\eqref{gs-height}. For $7\le m\le12$ we use $N<2^{119}$, which
follows from the stronger bound just proved, and go directly to
enumeration with $B=119$.

\casehead{Initial bounds for $13\le m\le1000$.}
For $2m\le N<(m+1)^2$, all prime factors above $m$ occur to
exponent one. We sieve for the largest prime factor of each integer
below $1001^2$. In every interval $[N-m,N]$ at least three
entries have largest prime factor exceeding $m$, contradicting
Lemma~\ref{two}.

The computation initializes the $e_i$ at $65$ and
tries $e=1,\ldots,64$ in \eqref{rule}, listing $b,c$ in steps of
$i/\gcd(i,e)$ and $(m-i)/\gcd(m-i,e)$, with only zero for an
empty cluster.
For each $d$ let
\[
 C=\{1\le i<m:e_i\ge4,\ e_{i-1},e_{i+1}\ge2\}.
\]
The program checks $C\ne\varnothing$. Put $a_i=\mathbf1_C(i)$
for any integer $i$ and set
\[
 W_p=\max_{0\le r<p}
 \sum_{\substack{0\le j\le m\\j\equiv r\bmod p}}(a_{j-1}+a_j+a_{j+1}).
\]
Every $j$ with $p\mid n_j$ lies in the same class modulo $p$.
By summing \eqref{gs-height} and dividing by $\log2$,
\[
 \log_2(N-m)<
 \frac{9|C|+\sum_{p\le m}W_p\log_2p}{2\sum_{i\in C}\gamma_{e_i}}.
\]
Take $l_j=\lfloor\log_2(j^{12})\rfloor$, $u_j=l_j+1$.
The first pass replaces $W_p$ by $3(\lfloor m/p\rfloor+1)$.
In either pass replace $\log_2p$ by $u_p/12$ in the right side,
take the floor and add $2$ to get $B$ with $N<2^B$,
using $N\le2(N-m)$.

\casehead{Iterating the smoothness test.}
As long as $12B>2l_{m+1}$, take
\[
 I=\{i:e_i l_{m+1}\ge12B\},\qquad h=|I|-\pi(m).
\]
All $n_i$ with $i\in I$ are smooth. If $h>0$ then
$(N-m)^h\le m!$ by \eqref{assign}. Thus with
$T=2\sum_{j=2}^m u_j$ we may replace $B$ by
\[
 \min\left(B,1+\left\lceil\frac{T}{24h}\right\rceil\right).
\]
If $m$ is even and $I$ consists only of odd indices, we may
replace $T$ by $\min(T,m u_m)$ using the stronger bound
$(N-m)^h<m^{m/2}$ on that progression. Stop when $h\le0$
or no improvement occurs. Reaching $12B\le2l_{m+1}$ leaves only
the range already sieved. Otherwise repeat once with the exact
$W_p$, starting from the smaller of the reduced first bound and the new bound.
These passes exclude $249016$ and $151$ pairs respectively.

\casehead{Enumeration.}
For each remaining pair $(m,d)$, order the indices in decreasing
order of $e_i$ with ties broken by increasing index.
Let $I$ now consist of the first $s$ indices, taking $s=2$ for
$m\le13$, $s=4$ for $14\le m\le23$, and $s=\pi(m)+1$ otherwise.
By \eqref{assign} some $i\in I$ has at most $\lfloor\pi(m)/s\rfloor$
assigned primes. Write $N-i=xy$ with $x$ the smooth part. Then
\begin{itemize}
\item For all but at most $\lfloor\pi(m)/s\rfloor$ primes $p\le m$,
$v_p(x)\le\max_{j\in I\setminus\{i\}}v_p(i-j)$.
\item Each prime divisor of $y$ exceeds $m$ and has exponent
at least $e_i$.
\end{itemize}
The assignment depends on the unknown $N$, but the individual bounds
depend only on $I$. We can therefore try every possible $i$ and
every admissible set of exceptions.

\casehead{Example.}
At $(m,d)=(7,2)$ we get $(e_i)=(7,3,1,2,2,1,3,7)$, so $I=\{0,7\}$.
One of $N,N-7$ has at most two assigned primes among $2,3,5,7$.
At every other prime in this list its valuation is at most that of
$7$. Every prime above $7$ occurs to exponent zero or at least seven.

\casehead{Testing a candidate.}
For each $i\in I$ we list the possible $y<2^B$ by
adjoining prime powers in increasing order of primes. We generate
the allowed $x$ by counting how many
exponents exceed the individual bounds. We test all $N=xy+i$ with
$xy<2^B$ and $N\ge 2m$ for $m\le12$, $N\ge(m+1)^2$ otherwise.
Using the bound on $xy$ in place of the bound on $N$ can only
enlarge the search.

For $p>m$ write $r=N\bmod p$. If $r\le m$, $e_r>1$ and
$N\not\equiv r\bmod p^2$, then $p\parallel N-r$, a contradiction.
Apply this test to the first four primes above $m$. For the first
$j\in I$ different from $i$, remove the smooth part of $N-j$ and
test membership in the list for $e_j$. Apply the prime test to the
remaining primes through $10000$. At $(m,N)=(8,16)$ the reciprocal is
Eisenstein at $2$ since $v_2\binom{16}j=4-v_2(j)$ for $1\le j\le8$.

Every enumeration checks $B\le119$ and $B\le17e_i$ for its selected
indices. Thus all primes occurring in the lists are below $2^{17}$.
Products are bounded by division before multiplying and the logarithm
bounds use only the bit lengths of $j^{12}\le1001^{12}<2^{120}$.
Unsigned $128$-bit integers suffice even after adding an index to
a candidate product. Every modulus $p^2$ in the rejection tests is
at most $10^8$. More explicitly the initial bound is
$B=2+\lfloor500R/(12D)\rfloor$, where
\[
 R=108|C|+\sum_{p\le m}W_pu_p\le108000+3\cdot1000\cdot501\cdot120,
 \qquad D=\sum_{i\in C}(131-\lceil590/e_i^2\rceil)\ge94
\]
with the chosen upper bounds for $W_p$ in each pass. Thus
$12B<10^9$ even before reduction.

\casehead{Totals.}
No candidate survives. The $824$ terminal enumerations involve $92\,877\,603$ smooth parts and
$82\,440\,551$ membership tests, counting repetitions. Together the
three stages account for $249\,016+151+824=249\,991$ pairs, exactly
$\sum_{m=7}^{1000}\lfloor m/2\rfloor$. This proves irreducibility
when $2m\le N$.

\section{Resultants in the long range}\label{sec:long}
\subsection{The contribution of a factor}
Assume $2m>N$. Suppose a monic factor $g\in\Z[X]$ of $P$ has
degree $d$ with $1\le d\le m/2$, and write $h=W/g$. At a root
of $g$, the derivative $W'=g'h+gh'$ becomes $g'h$. Multiplying
over the roots of $g$ therefore relates $\disc g$ to $\Res(g,h)$.
We bound the former at infinity and the latter at the finite primes.
The key local observation is that an entire edge of a Newton polygon
often belongs to a single factor.

Put
\[
 M=\binom{N-1}k,\qquad B=\log(NM),\qquad
 \ell=\log 2,\quad V=\log(N/k).
\]
Recall that $|\alpha|>1$ for a root $\alpha$ of $P$.
The coefficient of $X^i$ in $X^N-W$ equals
$(-1)^{k-i}\binom Ni\binom{N-1-i}{k-i}$ for $0\le i\le k$ by the
alternating partial binomial sum. The sum of the absolute values is
at most $2^k\binom Nk$. Since $W(\alpha)=0$ and $|\alpha|>1$, this gives
$|\alpha|^{N-k}\le 2^k\binom Nk$. Thus
\begin{equation}\label{upper-l}
 \log|\alpha|\le \tau,\qquad
 \tau=\frac{L}{N-k},\qquad
 L=k\log(2N)-\log(k!)\le k(V+1+\ell).
\end{equation}

Write $a=|g(0)|$, $R=|\Res(g,h)|$ and $x=N/d$. Since $a$ is an
integer greater than one,
\begin{equation}\label{upper-degree}
 \ell\le\log a\le d\tau,\quad
 0\le\log|g(1)|\le d(\ell+\tau),\qquad 2<x\le N\tau/\ell .
\end{equation}
Hadamard's inequality on the Vandermonde determinant of the roots
of $g$ scaled by $\exp(-\tau)$ gives $|\disc g|\le d^d\exp(d(d-1)\tau)$.
Multiplying \eqref{upper-id} at these roots gives
\begin{equation}\label{upper-resultant}
 R|\disc g|=(NM)^d|g(1)|^k/a .
\end{equation}

For any prime $p\in[N-k,N]$ put $r=N-p\le k$. Since $p>m>N/2$,
Lemma~\ref{two} with $i=r$, $e=1$ excludes a factor when $r=0$
and otherwise forces
\begin{equation}\label{upper-prime}
 d=\min(r,m-r).
\end{equation}

\begin{proposition}\label{upper-theorem}
Suppose $m=N-k-1>N/2$ and $k\ge2$. Then
$\sum_{i=0}^m\binom Ni X^i$ is irreducible over $\Q$.
\end{proposition}

\subsection{Counting pairs of roots locally}
Assume $k\ge2$ until Section~\ref{sec:first}. Our use of Newton
polygons centered at roots of unity follows the method of
Borisov, Filaseta, Lam and Trifonov \cite[Proposition~1]{BFLT}.
Here we need an upper bound that retains the dependence on $d$.
Let $p$ divide $N(N-1)\cdots(N-k)$ and write
\[
 u=v_p(NM),\quad e=\max_{0\le r\le k}v_p(N-r),\quad
 t=1+\lfloor\log_p k\rfloor,\quad c=t+\mathbf 1_{p=2},\quad b=\min(u,c).
\]
Counting multiples of each $p^j$ in $[N-k,N]$ and subtracting
$\lfloor k/p^j\rfloor$ gives $\max(0,e-t+1)\le u\le e$.
When $e\ge t$ let $n_p=N-r=p^e q$ be the unique multiple of $p^e$
in this interval. In particular $p\nmid q$.
\begin{lemma}\label{upper-local}
Only primes dividing $N(N-1)\cdots(N-k)$ can divide $R$.
For such a prime set
\[
 C_p=\frac{v_p(R)-kv_p(a)-(k+1)v_p(g(1))}{d}.
\]
Then there are nonnegative integers $E_p$ for $p>k$ such that
\begin{align*}
 C_p&\le b+\sum_{j=1}^{u-b}\min(1,n_p/(dp^j))&& (p\le k),\\
 C_p&\le \sum_{j=1}^{e-1}\min(1,n_p/(dp^j))+E_p/d && (p>k),
\end{align*}
where an empty sum needs no $n_p$ and, for $p>k$,
\begin{equation}\label{upper-aux}
 0\le E_p\le\min(k-1,d,q-1),\qquad
 E_p\le v_p(\Res(g,X^q-1)).
\end{equation}
\end{lemma}
\begin{proof}
By \eqref{upper-resultant} and $g(1)\mid P(1)=NM/(k+1)$ we have
the asserted support and
\[
 dC_p=du-v_p(\disc g)-(k+1)v_p(a)-v_p(g(1)).
\]
In particular $C_p\le u$, sufficient when $p\le k$ and $u\le c$.
In all remaining cases $e\ge t$.

Given a root $\alpha$ of $g$, the identity \eqref{upper-id} fixes
the total valuation of its differences from the other roots of $W$.
With $v=v_p$ on $\overline{\Q}_p$ we have
\begin{equation}\label{upper-budget}
  \sum_{\substack{W(\beta)=0\\\beta\ne\alpha}}v(\alpha-\beta)
   =v(W'(\alpha))=u+kv(\alpha-1)-v(\alpha).
\end{equation}
The roots are counted with multiplicity. Every summand is
nonnegative by integrality. For $v(R)$ we need only the pairs
with $\alpha$ in $g$ and $\beta$ in $h$. Those in different
residue classes contribute zero.

For $1\le j\le k$ we have
$v\binom{n_p}j\ge e-v(j)\ge e-t+1$. Multiplying the expansion of
$(1+Z)^{n_p}$ by $(1+Z)^r$ and truncating at degree $k$ gives
\begin{equation}\label{upper-reduction}
 W\equiv X^N-X^r\pmod{p^{e-t+1}}.
\end{equation}
In particular $\bar W=X^r(X^q-1)^{p^e}$. If $\alpha$ reduces to
zero, $\alpha^{n_p}-1$ is a unit, so $rv(\alpha)\ge e-t+1$.
Its contribution to $v(R)$ is therefore at most
$u-v(\alpha)\le u-(e-t+1)+k v(\alpha)$.

Since $p\nmid q$, the $q$th roots of unity lie in a finite
unramified extension and have distinct reductions. Each such
root $\zeta$ is the center of a class of $p^e$ roots of $W$,
counted with multiplicity. Write
$W(\zeta+Z)=\sum c_j Z^j$. For $j\le k$ we have $v(c_j)\ge e-t+1$
by \eqref{upper-reduction} and the same binomial estimate applied
at $\zeta$. For $k<j\le p^e$,
\[
 v(c_j)=v\binom Nj\ge e-\lfloor\log_p j\rfloor,\qquad
 v(c_{p^i})=e-i\quad(t\le i\le e).
\]
Indeed in $\binom Nj=\sum_{w=0}^r\binom rw\binom{n_p}{j-w}$
only $w=0$ can attain the bound for $j=p^i$. It does so because
$\binom{n_p-1}{p^i-1}$ is a unit since $(1+Z)^{n_p-1}$ agrees
modulo $p$ with $(1+Z)^{-1}$ through degree $p^e-1$.

For $c<i\le e$ the segment joining $(p^{i-1},e-i+1)$ to
$(p^i,e-i)$ is a full edge of the lower Newton polygon.
Indeed the successive slopes increase, the intervening points
lie above the chords and the coefficients beyond $p^e$ are integral.
For $j<p^t$ the lower bound is $e-t+1$. The chord starting at $p^t$
extends to height $e-t+1/(p-1)$ at zero. Equality with the lower
bound is possible at $p=2$, so there we start at $2^{t+1}$, with
intercept $e-t$.

In the class of $\zeta$ let $A_i$ be the roots at valuation
$1/D_i$ from $\zeta$, where $D_i=p^{i-1}(p-1)$ and $c<i\le e$.
The corresponding edge has length $D_i$. Any nonempty part of
this edge contributed by either factor has length divisible by
$D_i$, so $A_i$ lies entirely in one factor.

Consider pairs of roots in this class from different factors. Assign each
pair meeting one of these sets to the member farther from
$\zeta$. This is unambiguous since the two roots cannot belong
to the same $A_i$. There are $p^{i-1}$ roots closer to $\zeta$
than $A_i$. For each such root $\beta$, the ultrametric
inequality gives
\[
  \sum_{\alpha\in A_i} v(\alpha-\beta)=D_i\cdot(1/D_i)=1.
\]
This sum contributes to $v(R)$ exactly when $\beta$ and $A_i$
lie in different factors. The contribution at index $i$ in this class is therefore
at most $p^{i-1}$ and also at most the number of roots of $g$
in the class. For the latter bound, if $A_i$ lies in $g$, use
$D_i\ge p^{i-1}$. Otherwise only the closer roots of $g$
contribute. Summing over the $q$ classes gives
\[
 \min(d,qp^{i-1})=\min(d,n_p/p^{e-i+1}).
\]

\casehead{Primes $p\le k$.}
It remains to treat $u>c$. There are $J=e-c$ groups per unit
class, with $u-c\le J\le u$. For each of the remaining roots
$\alpha$ of $g$ in that class, the differences to these groups
already account for $J$ in \eqref{upper-budget}, regardless of
which factor contains them. Its remaining contribution is at most
$u-J+kv(\alpha-1)$. For a root reducing to zero we obtained at most
$u-J+kv(\alpha)$ since $J\le e-t+1$. The two subtractions in $dC_p$
cover the valuation terms. As $u-J\ge0$, it follows that
\[
 C_p\le u-J+\sum_{j=1}^J \min(1,n_p/(dp^j)).
\]
Bound the last $J-(u-c)$ summands by one to conclude.

\casehead{Primes $p>k$.}
Now $u=e$, $c=t=1$ and $p$ is odd. The zero class
is covered by $kv(a)$. The groups already counted leave $p$ roots
in each unit class. At $\zeta=1$, $k+1$ of them equal $1$ and
belong to $h$. If $p>k+1$ then $v(c_{k+1})=v\binom N{k+1}=e$,
as only $N-r$ is divisible by $p$ in the numerator. The edge from
$(k+1,e)$ to $(p,e-1)$ thus puts the other $p-k-1$ roots in
one factor. In either case the remaining contribution here is at
most $(k+1)v(g(1))$.

For $\zeta\ne1$, the complex root bound gives $W(\zeta)\ne0$.
If $v(W(\zeta))=e$, the edge from $(0,e)$ to $(p,e-1)$ puts
all $p$ roots in one factor. Otherwise $v(W(\zeta))>e$ and
\eqref{upper-id} gives $v(W'(\zeta))=e$. The polygon then passes
through $(1,e)$, giving one root at valuation at least one from
$\zeta$ and a single group of $p-1$ at valuation $1/(p-1)$.
Call the class split if these two parts belong to different factors.
The pairs between these two parts contribute exactly one to $v(R)$,
since each of the $p-1$ differences has valuation $1/(p-1)$.
The contribution to $v(\Res(g,X^q-1))$ is at least one, whichever
part belongs to $g$.
Indeed, for a root $\alpha$ reducing to $\zeta$ we have
$v(\alpha^q-1)=v(\alpha-\zeta)$. The singleton gives at least
one, and the $p-1$ other roots together give exactly one.

Let $E_p$ count the splits. They use distinct roots of $g$ and
distinct centers other than $1$. Consider
\[
 p^{-e}\left(X^r-\sum_{i=0}^k\binom Ni(X-1)^i\right),
\]
which is $p$-integral by \eqref{upper-reduction} and has degree
at most $k$. Its coefficient of $X-1$ is $-q$, a unit. Hence it
has at most $k$ distinct zeros modulo $p$. They include $1$ and
each split center $\zeta$, since the value at $\zeta$ is
$p^{-e}W(\zeta)$, of positive valuation. This proves
$E_p\le k-1$ and completes \eqref{upper-aux}.
\end{proof}

\subsection{Two inequalities in the factor degree}
We now sum the local inequalities. The terms indexed by $p^j$ in
Lemma~\ref{upper-local} are small once $p^j$ exceeds $x=N/d$.
The first estimate below sums them over all prime powers. The
second absorbs the first powers into the left side, leaving an
error of order $\sqrt x$ when $\rho=(k-1)/d$ is small.

Let $\theta(y)=\sum_{p\le y}\log p$ and
$\psi(y)=\sum_{p^j\le y,\ j\ge1}\log p$. For $y>0$ we use
\[
 \psi(y)\le1.03883y,\qquad
 \psi(y)-\theta(y)\le1.43\sqrt y,\qquad
 \theta(y)\le1.001y.
\]
The first two inequalities follow from \cite[Theorems~12--13, (3.35)--(3.36)]{upperRS}
and the third from \cite[proof of Proposition~4.4]{upperDus}.
Define
\begin{align*}
 S_0&=\psi(k)+\theta(k)+\ell=\sum_{p\le k}c\log p,\qquad
 S=S_0+\theta(k),\\
 D(x)&=\log(N/x)+(N/x+k+1)\tau+\ell,\qquad \rho=(k-1)x/N .
\end{align*}
The normalization of $C_p$ now gives, by \eqref{upper-resultant},
\[
 dB=d\sum_p C_p\log p+\log|\disc g|+(k+1)\log a+\log|g(1)|.
\]
Thus the discriminant bound and \eqref{upper-degree} give
\begin{equation}\label{upper-master}
 B\le D(x)+\sum_p C_p\log p.
\end{equation}
Here and below only primes dividing $N(N-1)\cdots(N-k)$ contribute
to a sum involving $C_p$.
\begin{lemma}\label{upper-ineq}
The existence of $g$ implies
\begin{align}
  (1-\lambda)(B-S_0)
  &\le D(x)+1.03883x\log(1/\lambda)
    &&(0<\lambda<1,\ \rho\le\lambda),\label{upper-I}\\
  B-S&\le\frac{2D(x)}{1-\rho}+1.68\sqrt x
    &&(\rho<1).\label{upper-II}
\end{align}
\end{lemma}
\begin{proof}
Subtract $\lambda B=\sum_p\lambda u\log p$ from both sides
of \eqref{upper-master}. In the range of \eqref{upper-I},
the first $b$ units of $u$ at each prime $p\le k$ leave at most
$(1-\lambda)c$ in $C_p-\lambda u$. For $p>k$, one unit of $u$
absorbs $E_p/d\le\rho\le\lambda$. The remaining terms for both
sets of primes are bounded in total by
\[
 \sum_{p,j\ge1}\big(\min(1,x/p^j)-\lambda\big)_+\log p
 =\int_\lambda^1\psi(x/z)\,dz
\le1.03883x\log(1/\lambda),
\]
where $(w)_+=\max(w,0)$.

For \eqref{upper-II} take $\lambda=(1+\rho)/2$.
For $p>k$, the exceptional term and the first summand together
contribute at most $1+\rho=2\lambda$ if $e\ge2$, and at most
$\rho\le\lambda$ if $e=1$. For $p\le k$, the initial term and the
first summand leave at most $(1-\lambda)(c+1)$.
The remaining terms with $j\ge2$ contribute at most
\[
 \int_\lambda^1 (\psi(x/z)-\theta(x/z))\,dz
 \le2.86(1-\sqrt\lambda)\sqrt x
 \le 1.68(1-\lambda)\sqrt x .
\]
Dividing by $1-\lambda=(1-\rho)/2$ proves \eqref{upper-II}.
\end{proof}

On every interval with $\log(N/x)>2$ where the stated bounds
on $\rho$ hold, both right sides are convex in $\log x$ for fixed
$\lambda$ in \eqref{upper-I}. For the second, expand
$(1-\rho)^{-1}=\sum_{j\ge0}\rho^j$. The terms reduce to positive
multiples of $x^{j-1},x^j$ and $x^j\log(N/x)$. The last has
second derivative $j x^j(j\log(N/x)-2)$ with respect to $\log x$.
Thus failure of either inequality at both endpoints excludes the
entire interval.

\section{Completion of the proof}\label{sec:complete}
We first prove Proposition~\ref{upper-theorem} for $k\ge2$.
The last subsection treats $k=1$ separately.

\subsection{The range \texorpdfstring{$N\ge10^6$}{N at least one million}}
Let $N\ge10^6$, $Z=\sqrt N$ and $z=\log N$. We first bound $k$
using two primes near $N$. When $k\log(N/k)$ is small compared
with $Z$, the two inequalities of Lemma~\ref{upper-ineq} will
then exclude all degrees. For larger $k$, the smallest possible
factor degrees require a simultaneous estimate for many primes.

Put $D_0=N/z^2$. There are two distinct primes in $(N-.1D_0,N)$.
For $10^6\le N\le4\cdot10^6$, a sieve of Eratosthenes
\cite{Programs} gives $160$ as the maximum distance to the second
prime strictly below $N$, whereas $.1D_0>500$. For larger $N$
apply Trudgian \cite[\S3.2, Corollary~2]{Trudgian} at
$v=N-.09D_0$ and $v=N-.04D_0$. Each of the intervals
$[v,v+v/(111\log^2 v)]$ contains a prime, since $v>3.8\cdot10^6$.
They are disjoint and contained in the desired interval, since
$\log v>.999z$ and their lengths are less than $.01D_0$.

If $k\ge .1N/z^2$, the distances of these two primes
from $N$ would both be at most $k$ and less than $m/2$, forcing
two different values of $d$ in \eqref{upper-prime}. Hence
$k<.1N/z^2$.
In particular
\[
 V>7.55,\qquad N/(N-k)\le1.0006,\qquad (k+1)/N\le.0006.
\]
Put
\[
 H=1.0006k(V+1.694),\qquad X=H/.693,\qquad
 D_*(x)=H/x+V+\log(k/x)+.694+.0006H .
\]
Then $N\tau\le H$, $x\le X$, $D(x)\le D_*(x)$ and
$X/N<.01$ by monotonicity of $(V+1.694)\exp(-V)$.
In particular $\log(N/x)>2$ throughout $2\le x\le X$.
As $\log(k!)\le k\log k-k+1+\log k$ and
$\log(N-k)>\log N-.001$, we have $B\ge k(V+.999)+V-1$.
Thus $B-S_0\ge T_0$ and $B-S\ge T$, where
\[
 (T_0,T)=
 \begin{cases}
 (3V-1.084,3V-1.778),&k=2,\\
 (k(V-1.051)+V-1.694,\ k(V-2.051)+V-1.694),&k\ge3.
 \end{cases}
\]
Here at $k=2$ we used $S_0=3\ell$ and $S=4\ell$.

All numerical comparisons can be made with rational bounds.
For $1\le u\le2$ put $w=(u-1)/(u+1)$. Truncating the series
$\log u=2\sum_{j\ge0}w^{2j+1}/(2j+1)$ after $s$ terms gives an error
at most $2w^{2s+1}/((2s+1)(1-w^2))$. The check of the numerical
inequalities uses $s=20$ and the finite search uses $s=10$.
\stephead{Degree bounds}

Set $y=(k/Z)(V+.999)$. We first consider $y<2.4$.
Since $V=\log(Z^2/k)>\log(Z(V+.999)/2.4)$,
substituting $V>7.55$ twice gives $V>8.24$.
Hence
\[
 (k-1)X/N<
 \frac{1.0006(2.4)^2(V+1.694)}{.693(V+.999)^2}<.968 .
\]
For $k\le150$ this bound improves to $.37$ by substitution
of $k=150$, $N=10^6$ in $kX/N$, using monotonicity.
For $k\le7$ it improves to $.001$ and $V>11.8$.

For an upper bound $c_*$ on $(k-1)X/N$ define
\begin{align*}
 F_1(x)&=\begin{cases}
 .87T_0-D_*(x)-2.12x,&k=2,\\
 .9T_0-D_*(x)-2.4x,&k\ge3,
 \end{cases}\\
 F_2(x)&=.995T-2D_*(x)-1.68\sqrt x,\\
 F_3&=(1-c_*)(T-2.24\sqrt{kV})-2V+2\log V-2.06-.0015kV .
\end{align*}
For $x\le8$ we have $\rho<.005$.
In \eqref{upper-I} use $\lambda=.13$ for $k=2$ and $.1$ for
$k\ge3$. The coefficients of $x$ are below $2.12$ and $2.4$,
respectively. Hence $F_1(x)>0$ excludes \eqref{upper-I} and
$F_2(x)>0$ excludes \eqref{upper-II} at such $x$. Likewise
$F_3>0$ excludes \eqref{upper-II} at $X$, since
$1.44kV\le X\le1.77kV$ and $H/X=.693$. Indeed
\[
 1.68\sqrt X\le2.24\sqrt{kV},\qquad
 2D_*(X)\le 2V-2\log V+2.06+.0015kV .
\]
The following entries are strict lower bounds at $k\ge k_0$,
$V\ge V_0$ in the indicated rows, with $k=2$ alone in row one.
\[
\begin{array}{rrrrrrr}
\toprule
 k_0&V_0&c_*&F_1(2)&F_1(8)&F_2(8)&F_3\\
\midrule
 2&13.12&.001&.4&.18&.33&2\\
 3&11.8&.001&.14&2&1&5\\
 8&7.55&.37&.5&15&9&7\\
 150&8.24&.968&211&758&527&11\\
\bottomrule
\end{array}
\]
Substitute $k_0,V_0$ for each row.
The first three functions in the table increase in $V$ and,
for $k\ge3$, in $k$, by differentiation.
For $F_3$ the derivatives in $k$ (when $k\ge3$) and $V$, divided by $V,k$
respectively, are bounded below by
\[
 (1-c_*)\left(1-\frac{2.051}{V}-\frac{1.12}{\sqrt{kV}}\right)-.0015,
 \qquad
 (1-c_*)\left(1-\frac{1.12}{\sqrt{kV}}\right)-\frac{1+c_*}{k}-.0015,
\]
both positive at each row's lower limits.
For $2\le k\le7$ use the first two rows, for
$8\le k\le150$ the third, and for $k>150$ the last.
Convexity now excludes $[2,8]$ by \eqref{upper-I}
and $[8,X]$ by \eqref{upper-II}.

Suppose $y\ge2.4$. Necessarily $k\ge150$ since
$150(\log N+1)<2.4Z$.
The first three tests in the third row still apply.
At $x=500$ we have $\rho<.28$ and
$.72T-2D_*(500)-1.68\sqrt{500}>530$ by substitution of
$k=150,V=7.55$ and the same monotonicity.
By convexity \eqref{upper-II} excludes $[8,500]$,
so it remains to treat $x>500$.

\stephead{A bound for all prime powers}
We use a second estimate which depends only on the reduction of
$W$ and will also control the contribution of many large primes
at once. For every prime dividing $N(N-1)\cdots(N-k)$,
\begin{equation}\label{upper-all-powers}
 C_p\le e-1+\min(1,X/p^e).
\end{equation}
This follows from $C_p\le u\le e$ when $p^e\le k\le X$.
Otherwise $e\ge t$ and $\bar W=U^r(U^q-1)^{p^e}$ by
\eqref{upper-reduction}, using $U$ as indeterminate.

For integral polynomials $A,D$ with $A$ monic, we have
$v_p(\Res(A,D))\ge\deg\gcd(\bar A,\bar D)$. Indeed, modulo $p$
all rows of the Sylvester matrix represent multiples of the gcd.
Thus the rank defect is at least the degree of the gcd. By Smith
normal form, at least this many invariant factors are divisible by $p$.
If $\bar g$ has $s$ distinct roots over $\overline{\F}_p$, then
$v_p(\disc g)\ge\deg\gcd(\bar g,\bar g')\ge d-s$. Consequently
\[
 d C_p\le d(u-1)+s-(k+1)v_p(a)-v_p(g(1)).
\]
The subtractions remove any roots $0,1$ from the count. The
remaining roots are common to $\bar g$ and $U^q-1$, so
\begin{equation}\label{upper-rank}
 d C_p\le d(u-1)+\min\{d,q-1,v_p(\Res(g,U^q-1))\}.
\end{equation}
Now use $u\le e$ and $q/d\le x/p^e$ to obtain \eqref{upper-all-powers}.

Put $Y=\max(k,1.3Z)$ and $Q=Z/1.3$.
For $e\ge2$ we bound the right side of \eqref{upper-all-powers}
by $1+\min(1,X/p^2)+(e-2)$. Thus only the second power needs
a weight other than one.
Pairing the exponents $2j,2j+1$ for $j\ge2$ gives
\[
 \sum_{i\ge3}\theta(N^{1/i})
 \le \theta(N^{1/3})+2(\psi(Z)-\theta(Z))
 \le 1.001 Z^{2/3}+2.86\sqrt Z <.191 Z .
\]
Hence
\begin{align*}
 \sum_{p\le Y} C_p\log p
 &\le1.001Y+.191Z+\int_0^1\theta(\sqrt{X/v})\,dv\\
 &\le1.001Y+.191Z+2.002\sqrt X
 <1.001Y+.191Z+.052yZ ,
\end{align*}
where $H/Z\le1.082y$ by $V>7.55$, $X=H/.693$, $y\ge2.4$ and $Z\ge1000$.

\stephead{Auxiliary resultants}
The use of a resultant to count primes at roots of unity goes
back in this problem to \cite[Lemma~14]{BFLT}. Here we take the
resultant with $g$ itself and choose the exponent so that one
resultant accounts for several possible orders.

For each prime $p>Y$ in our sum, $e=1$ and $q=n_p/p\le Q$.
To estimate the corresponding resultants together, choose the largest multiple $j$ of $q$
with $j\le Q$, so $j>Q/2$. Since $U^q-1$ divides $U^j-1$,
\eqref{upper-rank} gives $dC_p\le v_p(\Res(g,U^j-1))$.
The primes assigned to a fixed $j$ thus contribute together at
most $d^{-1}\log|\Res(g,U^j-1)|$. The resultant is nonzero, since
every root $\alpha$ of $g$ has modulus greater than one. Moreover
\[
 |\alpha^j-1|\le \exp(Hj/N)+1\le\tfrac32\exp(Hj/N),
\]
since $Hj/N>y/2.6>\log 2$.
Consequently
\begin{align*}
 \sum_{p>Y}C_p\log p
 &\le\frac1d\sum_{Q/2<j\le Q}\log|\Res(g,U^j-1)|\\
 &\le(3Q^2/8+Q)H/N+(Q/2+1)\log(3/2)<.223H+.157Z .
\end{align*}
Since $D(x)\le\log N+\ell+.0026H<.015Z+.0026H$
and $H/Z\le1.082y$, \eqref{upper-master} implies
\[
 y\le1.001\max(k/Z,1.3)+.363+.297y .
\]
For $k\le Z$ this yields $y<2.4$, a contradiction.
For $k>Z$ use $\max(k/Z,1.3)<y/8.549+1.3$ to obtain $y<3$,
whereas $y>8.549k/Z>8.549$. This completes the range $N\ge10^6$.

\subsection{Finite verification for \texorpdfstring{$k\ge2$}{orders at least two}}\label{sec:upperfinite}
For $7\le N<10^6$, the long-range computation \cite{Programs} considers
$2\le k\le\lfloor(N-3)/2\rfloor$. All logarithms in this
calculation have integer bounds. For $1\le n<2^{30}$ we compute
an integer $L_-(n)$ such that
\[
 L_-(n)\le 10^9\log n<L_-(n)+100.
\]
Write $n=2^ru$ with $1\le u<2$ and set $w=(u-1)/(u+1)$.
We use the first ten terms of
$\log u=2\sum_{j\ge0} w^{2j+1}/(2j+1)$. Rounding $10^9\log2$ down to
$693147180$ costs at most $29$ in total. Starting with
$\lfloor10^9w\rfloor$, multiplication by $w^2\le1/9$ with downward
rounding keeps the error of each scaled power at most $9/8$.
Including division by odd denominators and the series tail gives
error at most $29+20(9/8+1)+1<100$. The lower bound is strict
for $n\ge2$.

By \eqref{upper-prime}, skip prime $N$. For composite $N$ let
$r_1<r_2$ be its distances from the two preceding primes. If
$4r_2<N$, then $k<r_2$, since otherwise \eqref{upper-prime} would
give two different degrees. Put
\[
 L_+(j)=L_-(j)+100,\quad \ell_{\rm low}=L_-(2),\quad
 L_{\rm high}=k(L_+(2)+L_+(N))-\sum_{j=1}^k L_-(j).
\]
Since $\ell_{\rm low}<10^9\ell$ and $L_{\rm high}\ge10^9L$,
\eqref{upper-degree} gives
\[
 \left\lfloor\frac{(N-k)\ell_{\rm low}}{L_{\rm high}}\right\rfloor+1
 \le d\le\lfloor m/2\rfloor
\]
for each remaining $k$. Impose \eqref{upper-prime} whenever
$r_i\le k$. Factor $N,\ldots,N-k$ to obtain $e$ and subtract
the valuations of $k!$ from those of the product to obtain $u$.
Using Lemma~\ref{upper-local}, multiply \eqref{upper-master}
by $d$ to obtain the necessary inequality
\[
 d(B-\log d-\ell-C)-d(d+k+1)\tau
 -\sum_{(w,p)}\min(d,w)\log p\le0 ,
\]
where $C=\sum_{p\le k} b\log p$. Include in the list the weights
$w=n_p/p^j$ from the two local sums, and $w=\min(k-1,q-1)$
for each prime $p>k$ under consideration. Between consecutive breakpoints $d=w$ the exact left side is
concave. Thus positivity at the endpoints and the interior
breakpoints excludes the whole interval. Otherwise the program
tests all degrees. In each test it clears the denominator $N-k$
and rounds outwards to bound the left side from below.

Finally take primes $k+1<p<128$ with $N\bmod p>k$. Then
$p\nmid NM P(1)$. Since $\alpha(\alpha-1)P'(\alpha)=NM$ at
each root of $\bar P$, the translate $F=P(1+X)$ is squarefree
modulo $p$.
A surviving degree must be a subset sum of the factor degrees
modulo every such $p$. To recover the counts $a_i$ of factors
of degree $i\le m/2$ successively, use
\[
 \deg\gcd(F,X^{p^j}-X)=\sum_{i\mid j} ia_i .
\]
Once $a_j$ copies of $j$ have been included, larger factors
cannot change which sums up to $j$ are attainable. Stop at a prime once every degree
still under consideration is represented.

The code checks $k\le200$. Each scaled logarithm used is below
$1.5\cdot10^{10}$ and each of the at most $201$ numerator terms
has at most $20$ prime factors with multiplicity. Thus signed
$64$-bit arithmetic suffices for the sums. Products in the series
and degree tests are below $10^{32}$ and use signed $128$-bit
arithmetic. In the modular stage $N\le700$ is checked, so each
coefficient accumulates at most $1400$ terms below $128^2$ and
fits in $32$ bits.

The largest order examined is $136$. The $8\,259\,104$ pairs surviving
the degree and prime filters have maximum order $112$.
They leave $469$ triples $(N,k,d)$ for $117$ pairs $(N,k)$.
The largest remaining $N$ is $352$. The modular calculation
excludes every triple, using primes at most $71$.
This completes the proof of Proposition~\ref{upper-theorem}.

\subsection{The first derivative}\label{sec:first}
For $k=1$ the local calculation simplifies. It also reveals that
many primes divide a single integer, the linear coefficient of a
quotient formed from $g$ and its reciprocal.
Here $n=N-1$, $W=X^N-NX+n$, $L=\log(2N)$ and $\tau=L/n$.
As before take $d\le(n-1)/2$ and $h=(X-1)^2P/g$. Put
$a=g(0)$ and $b=h(0)$. Both exceed one, since the real roots
of $P$ are negative and all roots lie outside the unit circle. Moreover $ab=n$ and $\gcd(a,b)=1$, as a common
prime would divide $W'(0)=-N$. Write $A=\log a$ and $\eta=d/n$,
so $A/L\le\eta\le1/2$. Substituting the scaled Vandermonde bound
in \eqref{upper-resultant} and using $|g(1)|\ge1$ gives
\begin{equation}\label{firstlower}
 \frac{\log R}{n}\ge\eta\big(\log(N/\eta)-\eta L\big)
 \ge\eta(1-\eta)L\ge A-A^2/L .
\end{equation}
The last two inequalities use $\eta\le1/2$ and the monotonicity
of $s(1-s)$ on $[0,1/2]$.

\stephead{The residue classes}
For $p\mid nN$ write the multiple of $p$ among $n,N$ as
$n_p=p^e q$ with $p\nmid q$, and put $r=N-n_p\in\{0,1\}$.
Again $\bar W=X^r(X^q-1)^{p^e}$. The zero class contains at most
one root, so contributes nothing to $v_p(R)$. At a $q$th root of
unity $\zeta\ne1$ we
have $W(\zeta)=n_p(1-\zeta)$ and $v_p(W'(\zeta))\ge e$.
The binomial estimates of Lemma~\ref{upper-local} with $t=1$
therefore give the negative part of the Newton polygon through
\[
 (0,e),\ (p,e-1),\ (p^2,e-2),\ldots,(p^e,0).
\]
At $1$ start instead at $(2,e-v_p(2))$, omitting the duplicate
point when $p=2$. Indeed $1$ is a double root of $h$ and the
quadratic coefficient is $Nn/2$.

For odd $p$, each group of a given finite valuation in a class
lies in one factor by the denominator argument. Among the first
$p$ roots there is a contribution of at most two in the class
of $1$ and zero elsewhere. The subsequent groups contribute at
most $\sum_{j=2}^e p^{j-1}\le p^e/(p-1)$ per class.

At $2$ there is no contribution for $e=1$, since the two roots
at $1$ are fixed and every other class has one edge of slope
$-1/2$. For $e\ge2$ and $\zeta\ne1$ the first three displayed
points are collinear, with slope $-1/2$. Each factor receives
an even number of these four roots, so the only possible split
is two and two. In such a split each root $\alpha$ of $g$ among the
four has $v_2(W'(\alpha))=e$. The later groups account for $e-2$
of this sum, leaving at most two per root, hence four in all.
At $1$ the fixed pair and the next pair contribute at most two.
Including $\sum_{j=3}^e2^{j-1}$ for the later groups gives at most
$2^e$ per class. Summing over the $q$ classes and using
\eqref{firstlower} now gives
\begin{equation}\label{firstupper}
 A-A^2/L\le\frac{\log R}n\le
 \frac{2\log(nN)+N S_1}{n},\qquad
 S_1=\sum_{p^2\mid nN}\frac{\log p}{p-1}.
\end{equation}
For odd $p$ we used $\sum_{j=2}^e p^{j-1}\le p^e/(p-1)$ when $e\ge2$.

\stephead{A restriction from the first coefficient}
For any monic polynomial $f$ write $f^*(X)=X^{\deg f}f(1/X)$.
In $\Z[[X]]$ write
\[
 g/g^*=a-JX+O(X^2),\qquad h/h^*=b-KX+O(X^2).
\]
Comparison with $W/W^*$ gives $Jb+Ka=N$. In particular $J\ne0$
since $a>1$ and $a\mid n$. For $p\mid bN$, $\bar g(0)\ne0$.
In each nonzero class other than $1$ the multiplicity in $\bar g$
is divisible by $p$. Indeed, for odd $p$ the first group has $p$
roots and every later group has $p^{i-1}(p-1)$ with $i\ge2$.
For $p=2$ even the split group contributes an even number. Thus
\[
 \bar g=(X-1)^u V_1(X^p),\qquad \overline{g^*}=(1-X)^u V_1^*(X^p)
\]
for some $V_1\in\F_p[X]$. Their quotient belongs to
$\F_p[[X^p]]$, so $p\mid J$.
Writing $\rad$ for the product of distinct prime divisors, we obtain
\begin{equation}\label{first-rad}
 U=\rad(bN)\le |J|\le 2.5aA .
\end{equation}
Indeed, logarithmic differentiation and invariance under complex
conjugation give
\[
 |J|/a=\left|\sum_{g(\alpha)=0}(\alpha-\bar\alpha^{-1})\right|
 \le\sum_{g(\alpha)=0}2\sinh(\log|\alpha|)\le 2.5A,
\]
since $0<\log|\alpha|\le L/n<1$, $\sinh t\le t\sinh1$ for
$0\le t\le1$, and $\sum\log|\alpha|=A$.

\stephead{Comparison}
Assume first $N\ge10^6$, so $L>14.5$.
The product $T_1=\prod_{p^2\mid nN}p$ is at most $\sqrt a\,U$
because $a,b,N$ are pairwise coprime. Thus
\[
 S_1\le\frac{\log T_1}{10}
 +\sum_{p=2,3,5,7}\left(\frac1{p-1}-.1\right)\log p
 <1.435+.15A+.1\log(2.5A).
\]
Also $S_1\le\log(nN)$, so the right side in \eqref{firstupper}
is at most $S_1+.001$.
For $A\ge\log11$ this is less than $A-A^2/L$.
Indeed
\[
 A-A^2/14.5-1.436-.15A-.1\log(2.5A)
\]
is concave on $[\log11,7.25]$ and positive at both endpoints.
For $A\ge7.25$ use $A-A^2/L\ge A/2$ and compare derivatives.

Since $b,N>1$ are coprime, $U$ contains at least two distinct
primes coprime to $a$. For $a=2,3,4$ their product is at least
$15,10,15$ respectively, contrary to \eqref{first-rad}.
For $5\le a\le6$ the integer $a$ is squarefree,
so $T_1\mid U$ and $T_1\le 15\log6<30$.
For $7\le a\le10$ we have
$T_1\le\sqrt a\, U\le25\sqrt{10}\log10<210$.
Thus $T_1$ contains at most two or at most three primes,
respectively. As $\log p/(p-1)$ decreases,
$S_1<1.243$ or $S_1<1.646$, respectively, whereas
$A-A^2/L>1.43$ or $A-A^2/L>1.68$.

For $N<10^6$, we enumerate coprime $a,b\ge2$ with
$ab=N-1$
and $a^2\le2N$ by \eqref{upper-degree}. This last condition
implies $b\ge\lceil a/2\rceil$ for $a\ge3$, and the same bound
is automatic for $a=2$. The test \eqref{first-rad}, with
$\log a$ rounded upwards, leaves $429$
pairs. The test \eqref{firstupper} leaves only
\[
 N\in\{16,36,64,81,100,225,289,676\}.
\]
The same modular degree test as in Section~\ref{sec:upperfinite} excludes
all eight values, using primes at most $23$. To check \eqref{firstupper}, replace $A$ outside the
square by its lower approximation, and $A^2$ by an upper
approximation. A lower bound for $L$ now gives a lower bound
for the left side. On the right round upwards, also when dividing
by $p-1$. This settles the first derivative.

The supplement \cite{Programs} gives the modular factorizations used here and
in Section~\ref{sec:upperfinite}. A separate verifier checks the products directly for $B_{N,m}$. By \eqref{equiv},
reversal preserves the factor degrees at each prime used.
For each listed monic factor $f$ of degree $h>1$ it verifies
\[
 f\mid X^{p^h}-X,\qquad
 \gcd(f,X^{p^{h/r}}-X)=1\quad\text{for every prime }r\mid h.
\]
This is Rabin's irreducibility test \cite{Rabin}. In all, $657$
irreducible factors certify $1\,203$ degree exclusions by subset sums.

\begin{proof}[Conclusion of the proof of Theorem~\ref{main}]
For $2m\le N$ use Section~\ref{sec:height}. For $2m>N$ use
Proposition~\ref{upper-theorem} if $k\ge2$ and the preceding argument
if $k=1$. The equivalence follows from \eqref{equiv}.
\end{proof}

\appendix
\section{Height estimates for triples and pairs}\label{sec:descent}
We prove Lemmas~\ref{gs-h} and~\ref{heightpair}. Both follow from
one estimate for an algebraic number and its negative. We state it
first, derive it from the height inequality on the projective line,
and then apply it to the integers in the two lemmas.

\subsection{A height inequality for two signs}\label{sec:sg-height}
Our aim is to turn a high prime power dividing an integer into a
large local contribution to a height inequality. To see how the
two signs enter, consider the middle integer $n$ of a triple and
choose $x$ with $x-x^{-1}=2\mathrm i n$, where $\mathrm i^2=-1$.
Then
\[
 (x-1)(x+1)=2\mathrm i n x .
\]
At an odd prime dividing $n$, one of $x-1,x+1$ has exactly the
valuation of $n$. Which sign occurs depends on the place. We apply
the estimate to $x$ and $-x$ together so that this choice disappears
on averaging. The estimate also measures how the approximation
behaves under an approximate derivation, called a jet.

Write $\nu=\nu_p$ on $\mathbb C_p$, normalized by $\nu(p)=1$,
$\nu(0)=+\infty$. Following \cite{Cyclic}, a \emph{jet} is a map
$\mathcal D:\overline{\Q}_p\to\mathbb C_p$ satisfying
\begin{align*}
 \nu(\mathcal D(x+y)-\mathcal D x-\mathcal D y)
    &\ge\min(\nu(x),\nu(y)),\\
 \nu(\mathcal D(xy)-x\mathcal D y-y\mathcal D x)&\ge\nu(x)+\nu(y).
\end{align*}

A jet need only respect addition and the product rule to the
precisions shown. In particular, its value on an integer need not
vanish. The loss of one unit of valuation in the next proposition
is important when using it on prime powers.

\begin{proposition}[Two signs]\label{heightprop}
Let $a,b$ be nonzero algebraic numbers and put $x=a/b$.
Suppose $|x|\ne1$ at some complex embedding. At each embedding into
$\overline{\Q}_p$ put $\delta=\mathbf1_{p=3}$. For each
$z\in\{x,-x\}$ choose a local contribution $d(z)$ by one of
the following rules. The choices may depend on the embedding and
on $z$. The inequalities involving $\mathcal D$ must hold for every jet.
\begin{enumerate}
 \item If $\nu(\mathcal Dz)\ge\nu(z)-L$ for $L\ge0$, we may take
 \[
 d(z)=-\delta/2+\min(0,|\nu(z)|/3-L).
 \]
 \item If $\nu(z-\epsilon)\ge t$, $\nu(\mathcal D(z-\epsilon))\ge t-1$
 for $\epsilon=\pm1$, $t>3\delta/2$, write
 $b_\epsilon=\delta\mathbf1_{\epsilon=1}$,
 $c=t-\delta/2-b_\epsilon$. We may take
 $d(z)=b_\epsilon+\min(0,c-1)$. If $c\ge1$ we may also take
 \[
 d(z)=b_\epsilon+\frac{4\lambda_\epsilon\sqrt{c^2-1}-2c}{3},
 \qquad\lambda_+=(4/3)^{-1/8},\quad\lambda_-=12^{-1/8}.
 \]
\end{enumerate}
Let $(g_p)$ be a finitely supported real sequence indexed by the
primes. Suppose that at every finite embedding
\[
 u=\tfrac23\min\{\nu(a),\nu(b)\},\qquad
 g_p\le u+\tfrac12\bigl(d(x)+d(-x)\bigr).
\]
If $\log(|a|^{2/3}+|b|^{2/3})\le A$ at every complex embedding, then
\begin{equation}\label{sg-glob}
 \sum_p g_p\log p<A.
\end{equation}
\end{proposition}

The first rule accounts for the loss when we have no useful
approximation to a sign. We call this the \emph{inactive} choice.
We call the two choices in the second
rule \emph{light} and \emph{active}, respectively. Only the active choice can give a
gain growing linearly with $t$.

\stephead{Elementary properties of jets}
The jet inequalities give $\mathcal D0=0$, $\nu(\mathcal D1)\ge0$,
then $\nu(\mathcal Dk)\ge0$ for all integers $k$ by sums and
negatives. Factoring off $p^{\nu(k)}$ and using the product rule gives
$\nu(\mathcal Dk)\ge\nu(k)-1$ for $k\ne0$.
If $\nu(\mathcal Dz)\ge\nu(z)-L$ with $L\ge0$, applying the
product rule to $z\cdot z^{-1}$ gives
$\nu(\mathcal D(z^{-1}))\ge-\nu(z)-L$.
Such bounds persist on changing sign by the sum rule at $z+(-z)$.
If $z^2=k\in\mathbb Z\setminus\{0\}$, comparing $2z\mathcal Dz$
with $\mathcal Dk$ gives
\begin{equation}\label{sg-sqrt}
 \nu(\mathcal Dz)\ge\tfrac12\nu(k)-1-\nu(2),\qquad
 \nu(\mathcal Dz)\ge-\nu(2)\ \text{if }\nu(k)=0.
\end{equation}

\subsection{The height inequality on the projective line}
To prove Proposition~\ref{heightprop}, write $z=y^3$ and change
coordinates so that the six points above $1,-1$ become rational
directions. A height inequality on the projective line can
then measure proximity to these directions. The two triples of
directions have different lengths, which explains the two constants
$\lambda_+,\lambda_-$. The construction is adapted from
\cite[\S\S3--4]{BealPaper} and \cite{Cyclic}. Our starting point is the
two-layer inequality of \cite[Corollary~3.5, p.~19]{Spectral}.

Let $K/\Q$ be a finite Galois extension. At a finite place $v\mid p$
use $\nu_v(p)=1$ and write
\[
 \langle f\rangle=\sum_p\sum_{v\mid p}
 \frac{[K_v:\Q_p]}{[K:\Q]}\,f_v\log p .
\]
In particular $\langle f\rangle=\sum_p f_p\log p$ if $f_v=f_p$ above $p$.
Write $\operatorname{av}_\tau$ for the average over the complex
embeddings of $K$. For a nonzero row $Y=(Y_0,Y_1)$ over $K$ set
\[
 \mathcal Q(Y)=\frac{3|Y_0|^2+|2Y_1+Y_0|^2}{2\sqrt3},\quad
 m_v(Y)=\min_i\nu_v(Y_i),\quad
 h(Y)=\operatorname{av}_\tau\log\mathcal Q(\tau Y)-2\langle m(Y)\rangle ,
\]
where $\mathcal Q$ is evaluated on complex rows. Its matrix is
positive definite of determinant one. By the product formula $h$
depends only on the line $[Y]$.

Suppose $[Y]\notin\mathbb P^1(\Q)$. At each finite place choose a
basis $\alpha,\beta$ of $\Z^2$ of determinant one and write
\[
 Y=P\alpha+R\beta,\qquad s=R/P,\qquad
 \sigma=\tfrac12\log\mathcal Q(\alpha).
\]
Thus $P\ne0$, and $\sigma\ge0$ since
$\mathcal Q(\alpha)=2(\alpha_0^2+\alpha_0\alpha_1+\alpha_1^2)/\sqrt3$.
The basis, and hence $s$ and $\sigma$, may depend on $v$.
Fix an embedding at $v$ to evaluate jets. Choose real numbers
$C,E,w$, zero at almost all places, such that
\[
 C,w\ge0,\qquad E\le C,\qquad \nu_v(s)\ge C,\qquad
 \nu_v(\mathcal D s)\ge E\quad\text{for every jet}.
\]
If the finitely supported numbers $G_v$ satisfy
\begin{equation}\label{des-integral}
 3G_v\le\int_{1/4}^1\min\{w,2C/u-w,E/u\}\,\frac{du}{u}-\sigma w ,
\end{equation}
then
\begin{equation}\label{des-input}
 \langle G\rangle\le h(Y)+K_+(4),\qquad K_+(4)<-0.6378 .
\end{equation}

We give the translation of \cite[Corollary~3.5]{Spectral}, including
the local coefficient appearing in its second layer.
The metric in that corollary is given by a matrix $L\in\mathrm{SL}_2(\mathbb R)$.
Choose $LL^{\mathsf t}$ equal to the matrix of $\mathcal Q$. The
heights of $[Y]$ and $[\alpha]$ there are $h(Y)/2$ and $\sigma$,
respectively. The latter identity uses primitivity of $\alpha$.
Take $T=4$, the unrestricted sign $+1$ in the constant, and
\[
 c_v=C\log p,\qquad d_v=E\log p,\qquad S_v=\sigma .
\]
In the maximum in \cite[(3.12)]{Spectral}, try the weight
$w\log p/4$. Changing the integration variable from $4u$ to $u$,
and using $1-1/T=3/4$, gives the right side of \eqref{des-integral}
times $(\log p)/3$. Thus $G_v\log p$ is a lower bound for that
maximum with its normalization. This gives \eqref{des-input}.
The numerical bound is tabulated in \cite[p.~21]{Spectral}.
It can also be checked directly from \cite[(3.11)]{Spectral}, since
only the prime powers $2$ and $3$ contribute to the sum there.

\stephead{Why the jet hypothesis suffices}
We verify that the first-order coefficient $\partial s$ of
\cite[\S\S2.1, 2.3]{Spectral} is the value of a jet in the sense of
Section~\ref{sec:sg-height}. We recall the few facts about the
coefficient ring needed for this verification. In the notation of
that reference let
\[
 \mathcal A=W(\mathcal O_{\mathbb C_p^\flat}),\quad
 \theta:\mathcal A\longrightarrow\mathcal O_{\mathbb C_p},\quad
 \ker\theta=(\xi),\quad
 \mathcal H=\mathcal A[1/p]/(\xi^2).
\]
Here $\mathcal A$ is the ring of Witt vectors of the valuation ring
of the tilt of $\mathbb C_p$ and $\theta$ is Fontaine's evaluation.
For a fixed system of compatible $p$-power roots of $p$ we may
take $\xi=p-[p]$ by \cite[Lemmas~3.9--3.10 and Remark~3.11]{BMS}. Evaluation on
$\mathcal H$ has residue field $\mathbb C_p$ and square-zero kernel.
Multiplication by $\xi$ identifies this field with the kernel.
For each $r\in\overline{\Q}_p$ let $\widetilde r$ be the unique
lift annihilated by its minimal polynomial over $\Q_p$. Indeed,
the derivative at $r$ is nonzero, so a single Newton step corrects
any lift modulo $\xi^2$. Applying this to a primitive element of
each finite extension shows that these lifts respect sums and products.

For each integral $r$ choose compatible $p$-power roots and let
$[r]$ denote their Teichm\"uller representative, with $[0]=0$.
Use quotients for nonintegral $r$, which is possible since
every bracket evaluating to a nonzero element is invertible in
$\mathcal H$. More explicitly, multiply the chosen root sequence
by one of sufficiently large valuation and divide the resulting
bracket by the bracket of the multiplier. By multiplicativity on
root sequences, $[b]/[a]$ comes from $\mathcal A$ whenever
$a\ne0$ and $\nu(b)\ge\nu(a)$. Indeed the coordinatewise quotient
is then integral. Put
\[
 Dr=\theta\big((\widetilde r-[r])/\xi\big).
\]
Division here means taking the coefficient of $\xi$ in the kernel.
Fix $a\ne0$ with $\nu(a)\le\nu(b)$. The element
$([a+b]-[a]-[b])/[a]$ comes from $\mathcal A$ and evaluates to
zero, so it comes from $\xi\mathcal A$. For $ab\ne0$ the
same holds for $[ab]/([a][b])-1$. Taking coefficients of $\xi$
shows that the additive and multiplicative errors of $D$ belong to
$a\mathcal O_{\mathbb C_p}$ and $ab\mathcal O_{\mathbb C_p}$,
respectively. The zero cases are immediate. Thus $D$ is a jet.
For integral $s$ this is exactly the construction of $\partial s$.
Changing the chosen roots changes $Ds$ by an element of
$s\mathcal O_{\mathbb C_p}$, which is harmless since $E\le\nu_v(s)$.

\stephead{Choosing the local weights}
Two choices suffice in \eqref{des-integral}. If $s$ is integral
and $\nu_v(\mathcal D s)\ge E$ with $E\le0$, take $C=w=0$ and
$G_v=E$, since the integral is $3E$.
For $C\ge E\ge0$ we choose $w$ so that the logarithms in the integral
cancel the term $\sigma w$. We claim that we may take
\begin{equation}\label{des-weight}
 w=2e^{-\sigma/2}\sqrt{E(2C-E)},\qquad G_v=2(w-C)/3 .
\end{equation}
If $E=0$ this is immediate. For $E>0$ put
\[
 I(T)=\int_{1/4}^1\min\{w,T/u\}\,\frac{du}{u}
 \ \ge\ w\log(4T/w)+w-T\qquad(T>0).
\]
Splitting at $T/w$ gives equality when this point belongs to $[1/4,1]$.
Otherwise the bound follows from $\log r\le r-1$ with $r=4T/w$
or $T/w$. Since $E\le C$, the integral in \eqref{des-integral} is
$I(E)+I(2C-E)-w\log4$. It is therefore at least
\[
 2(w-C)+w\log\!\left(\frac{4E(2C-E)}{w^2}\right)
 =2(w-C)+\sigma w,
\]
as required.

\subsection{The six directions and their heights}
Fix a primitive cube root of unity $\omega$. For each of $z=x,-x$
choose $y$ with $y^3=z$. Work in a finite Galois extension $K$ of
$\Q$ containing $a,b,\omega$ and both chosen roots. Set
\[
 Y=Y(y)=(1-y,\omega-\omega^2y),\qquad
 \Delta=\omega-\omega^2,\qquad \Delta^2=-3 .
\]
Since $z\ne1$, the first coordinate is nonzero.
The point $[Y]$ is nonrational. Indeed, if its slope were a rational
number $r$, then $y=(r-\omega)/(r-\omega^2)$ would have absolute
value one at every complex embedding, contrary to our hypothesis
on $x$. Direct expansion gives
$\mathcal Q(Y(y))=\sqrt3(1+|y|^2)$.

At $v\mid p$ abbreviate
$\nu=\nu_v$, $\delta=\mathbf1_{p=3}$, $\kappa=\delta/2=\nu(\Delta)$.
The change from $(1,y)$ to $Y=Y(y)$ has integral coefficients
and determinant $\Delta$. Applying it and its adjugate gives
\[
 0\le\rho_v:=m_v(Y)-\min(0,\nu(y))\le\kappa .
\]
Since $3\nu(y)=\nu(a)-\nu(b)$, we have
$2m_v(Y)=u_v+2\rho_v-\frac23\nu(b)$ with $u_v$ as in
Proposition~\ref{heightprop}. The product formula for $b$ now gives
\begin{align*}
 h(Y)&=\tfrac12\log3+
   \operatorname{av}_\tau\log\bigl(|\tau a|^{2/3}+|\tau b|^{2/3}\bigr)
       -\langle u+2\rho\rangle\\
 &\le A+\tfrac12\log3-\langle u+2\rho\rangle .
\end{align*}
We shall realize the local contribution
\begin{equation}\label{des-gain}
 G_v=d(z)-2\rho_v .
\end{equation}
Thus the change of local coordinates costs exactly the amount
already subtracted from the height.

\stephead{The local calculation}
Write $D=\mathcal D$. We say that $r$ has depth $b_0$ if
$\nu(r)\ge b_0$ and $\nu(Dr)\ge b_0-1$ for every jet.
Products add depths, sums preserve their minimum, and one can
subtract a denominator's depth on division if its valuation equals
that depth. These assertions follow from the jet inequalities,
using $D(1)$ integral in the inverse rule. Applying those inequalities
to $\omega^2+\omega+1=0$ gives $\nu(D\omega)\ge-\kappa$,
since $2\omega+1=\Delta$. The same bound holds for $\omega^2$,
so $\Delta$ has depth $\kappa$.

\casehead{The first rule.}
Write $r=\nu(y)$ and $r_0=\min(0,r)$. The product rule applied to
$z=y^3$ gives $\nu(Dy)\ge r-L-\delta$. In
\[
 Y_0DY_1-Y_1DY_0=\Delta Dy+\text{error}
\]
the error has valuation at least $2r_0-\kappa$. Indeed,
$DY_0+Dy$ and $DY_1+\omega^2Dy$ have valuations at least
$r_0$ and $r_0-\kappa$, respectively.
The main term has valuation at least
$2r_0+|r|-L-\kappa$, so the left side has valuation at least
$2r_0+d(z)$ by the first rule.
Use the standard basis or its rotation by a right angle so that
$\nu(P)=m_v(Y)$ and $s$ is integral. Applying the jet rules to
$R=Ps$ shows that $P^2Ds$ differs from the left side above by
a term of valuation at least $2m_v(Y)$, also when one coordinate
has changed sign. Hence $\nu(Ds)\ge d(z)-2\rho_v$.
The zero weight choice gives \eqref{des-gain}.

\casehead{The two choices near a sign.}
Suppose $z-\epsilon$ has depth $t>3\delta/2$. Then $y$ is a unit.
Among the three cube roots $\xi$ of $\epsilon$, one satisfies
$\nu(y-\xi)\ge t-\delta$. Indeed the three quotients
$(y^3-\epsilon)/(y-\xi)$ sum to $3y^2$, so at least one has
valuation at most $\delta$. In fact $y-\xi$ has depth $t-\delta$.
To see the derivative bound write $e=y/\xi-1$ and use
\[
 e^3+3e^2+3e=\epsilon^{-1}(z-\epsilon).
\]
The jet of the left side differs from $3(1+e)^2De$ by a term of
valuation at least $t-\delta$, since every summand contains $e$
and $D3$ is integral. As $\delta\le1$, we obtain
$\nu(De)\ge t-\delta-1$. Multiplication by the root of unity
$\xi=\pm\omega^j$, of depth zero, proves the assertion.

Write $Y(\xi)=M\alpha$ with $\alpha$ a primitive integral row. The
two starting rows and the rotation formula are
\[
 Y(1)=\Delta(0,1),\qquad Y(-1)=(2,-1),\qquad
 Y(\omega^2\xi)=\omega Y(\xi)
 \begin{pmatrix}-1&1\\-1&0\end{pmatrix}.
\]
The matrix preserves $\mathcal Q$ and has determinant one. Iterating
it gives the following rows, up to sign.
\[
\begin{array}{c|c|c|c}
 \epsilon & M & \alpha & \sigma\\ \hline
  1 &\Delta &(0,1),\ (1,0),\ (1,-1)&\tfrac14\log(4/3)\\
 -1 &1 &(2,-1),\ (-1,2),\ (1,1)&\tfrac14\log12
\end{array}
\]
In the column for $M$ we have suppressed powers of $\omega$ and a
possible sign. These are units of depth zero, so $M$ has valuation
and depth $\phi=b_\epsilon/2$. Complete $\alpha$ to an oriented
integral basis. The difference $Y(y)-Y(\xi)$ has both coordinates of depth
$t-\delta>\kappa$, so $\rho_v=\phi$ and $P-M$ has depth $t-\delta$.
In particular $P$ has valuation and depth $\phi$. Taking determinants
gives
\[
 MR=\Delta(y-\xi),\qquad
 s=\frac{\Delta(y-\xi)}{MP}.
\]
The slope is nonzero since $z\ne\epsilon$, and has depth
$t-\delta+\kappa-2\phi=t-\kappa-b_\epsilon=c>0$.
The zero weight choice with $E=\min(0,c-1)$ proves the first
alternative. For $c\ge1$ apply \eqref{des-weight} with $C=c$, $E=c-1$.
Since $e^{-\sigma/2}=\lambda_\epsilon$, the result is precisely the
value required in \eqref{des-gain}.

\stephead{Summing the estimates}
Outside a finite set of places, $a,b,x\pm1$ are units,
$p\ne3$, and $g_p=0$. There only the first rule applies and both
values $d(x),d(-x)$ are nonpositive. Their sum must be nonnegative,
so both vanish. We can take $C=E=w=G_v=0$ there.
Applying \eqref{des-input} separately for each sign, we see that
the term $\langle 2\rho\rangle$ in the height cancels the identical
term in \eqref{des-gain}. Thus
\[
 \langle u+d(z)\rangle
 \le A+\tfrac12\log3+K_+(4)<A-0.08 .
\]
Averaging over the two signs gives
$\sum_p g_p\log p\le\langle u+\tfrac12(d(x)+d(-x))\rangle<A$,
as claimed. \qed

\subsection{Application to integers}

\stephead{The gain at a single prime}
When the ratios $z,-z$ satisfy the second rule at opposite signs
with the same $t\ge2$, denote the average active value by $G_p(t)$
whenever the active choice is applicable. For $p\ne3$,
\[
 G_p(t)=\frac{4\lambda\sqrt{t^2-1}-2t}{3},\qquad
 \lambda=\tfrac12(\lambda_++\lambda_-)>0.8488 .
\]
The last inequality follows from $\lambda_+>0.96466$,
$\lambda_->0.73299$ by eighth powers. In particular
\begin{equation}\label{sg-gain}
 G_p(t)\ge0.465t-0.5\quad(t\ge2),\qquad
 G_p(t)/t\ge0.465-0.590/t^2\quad(t\ge3).
\end{equation}
For the first bound $G_p(2)>0.6$ and $G_p'(t)>0.465$.
For the second use $\sqrt{1-t^{-2}}\ge1-0.52t^{-2}$ when $t\ge3$,
by squaring. At $p=3$ the light choice gives average at least
$1/4$ for $t=2,5/2$. For $t\ge3$ the two active scores use
$c=t-3/2,t-1/2$. The terms after $b_\epsilon$ are nonnegative for $c\ge3/2$
and their average has derivative exceeding $0.465$. The average
including the two values of $b_\epsilon$ is at least $1/2$ at $t=3$. Thus at
$3$ we can use the average lower bound $0.465t-1$ for
$t=2,5/2$ or $t\ge3$.

\begin{proof}[Proof of Lemma~\ref{gs-h}]
Put
\[
 \eta=\sqrt{n^2-1},\qquad x=\mathrm i(n+\eta),\qquad
 a=\sqrt x,\qquad b=a^{-1}.
\]
The identity $x-x^{-1}=2\mathrm i n$ makes one of $x-1,x+1$
small at each prime dividing $n$. Since $x$ satisfies a monic
quadratic with coefficients in $\Z[\mathrm i]$ and constant term $-1$,
the numbers $x,a,b$ are algebraic units. At infinity $|x|$ is
$T=n+\sqrt{n^2-1}>1$ or $T^{-1}$. By concavity,
\[
 |a|^{2/3}+|b|^{2/3}=T^{1/3}+T^{-1/3}
 <2\big((T+T^{-1})/2\big)^{1/3}=2n^{1/3}.
\]
Thus we may take $A=\tfrac13\log n+\log2$.
Write $v=\nu_p$ and $D=\mathcal D$. We claim that in
\eqref{sg-glob} we may take
\[
 g_p=(\tfrac13+\gamma_f)v(n)
     -\tfrac12\mathbf1_{p\le m,\ p\mid n(n^2-1)}
     -\tfrac12\mathbf1_{p\mid6}.
\]

\casehead{Primes dividing $n$.}
Let $r=v(n)>0$. Since $v(x-1)+v(x+1)=r+v(2)$ and
the smaller valuation is at most $v(2)$, there is a sign
$\epsilon$ such that $u=x-\epsilon$ satisfies $v(u)\ge r$.
The key point is to retain this precision under the jet, up to
the loss of one unit. Apply the jet rules to
\[
 u(2\epsilon+u)=2\mathrm i n(\epsilon+u).
\]
The differences $D(2\epsilon+u)-Du$ and $D(\epsilon+u)-Du$
are integral. Their multipliers have valuations at least $r$
and $r+v(2)$, respectively, and the product errors have valuation
at least $r+v(2)$. Also $v(D(2\mathrm i))\ge0$ by
\eqref{sg-sqrt} and the product rule, whence
$v(D(2\mathrm i n))\ge r+v(2)-1$.
Collecting the terms in $Du$ gives
\[
 v\bigl(2(x-\mathrm i n)Du\bigr)\ge r+v(2)-1.
\]
Here $x-\mathrm i n=\mathrm i\eta$ is a unit. Hence $v(Du)\ge r-1$,
also at $2$. The opposite sign works for $-x$.

For $p>m$ use the second bound in \eqref{sg-gain} with $t=r\ge f$,
since $1/3+\gamma_f<.465-.590/f^2$. For $p\le m$ and $r\ge2$
use the first bound or its variant at $3$. When $r=1$ use the light
choice except at $3$, where $v(Dx)\ge0$ permits the inactive choice
with $L=0$.

\casehead{Primes not dividing $n$.}
At an odd prime, \eqref{sg-sqrt} gives
$v(Dx)\ge-\tfrac12\mathbf1_{v(n^2-1)=1}$.
Such a simple divisor is at most $m$. If $p=2$, then $n$ is odd,
so $v(n^2-1)\ge3$, $v(D\eta)\ge-1/2$ and $v(Dx)\ge-1$.
In each case the inactive choice gives the required bound.

Finally, subtract $\tfrac13\log n$ from \eqref{sg-glob} and multiply
by two. The constant is $2\log2+\log6=\log24$.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{heightpair}]
To make a prime divisor of either $U$ or $V$ bring $x$ close to
a sign, set
\[
 a=\sqrt U+\sqrt V,\qquad b=\sqrt U-\sqrt V,\qquad x=a/b .
\]
Then $ab=H$ and $x>1$ when both square roots are positive.
At any embedding the two absolute values are $\sqrt U+\sqrt V$
and $\sqrt U-\sqrt V$ in some order. Again by concavity,
$|a|^{2/3}+|b|^{2/3}\le2U^{1/3}$, so $A=\tfrac13\log U+\log2$
suffices.

We claim that at every finite place we can use
\[
 g_p=\alpha\nu_p(UV)-(\tfrac12+\alpha)\mathbf1_{p\le m,\ p\mid UVH}
                     -\tfrac12\mathbf1_{p=3}.
\]
Put $r=\nu(UV)$. When $r>0$, both $a,b$ are units and one of
$x\pm1$ is $2\sqrt C/b$ for the divisible member $C$ of $U,V$.
With $t=r/2$, its valuation is $t+\nu(2)$ and its jet
valuation is at least $t-1$. Indeed \eqref{sg-sqrt} gives
$\nu(\mathcal D(2\sqrt C))\ge t-1$ and
$\nu(\mathcal Db)\ge-1/2-\nu(2)$. Thus the inverse and product
rules give the assertion, since the term
$(2\sqrt C)\mathcal D(b^{-1})$ has valuation at least
$t+\nu(2)-1/2-\nu(2)=t-1/2$, also at $2$.
For $p>m$, $t\ge q/2$ gives $G_p(t)\ge2\alpha t$.
Indeed \eqref{sg-gain} applies and $.2325-1.18/q^2\ge\alpha$
for both choices.
For $p\le m$ and $t\ge2$ the lower bounds
$0.465t-0.5-\mathbf1_{p=3}/2$ suffice. For $r=1,2,3$, we have
$\nu(\mathcal Dx)\ge\min(0,t-1)$, so the inactive rule suffices,
since $\alpha r+\max(0,1-t)\le\tfrac12+\alpha$.

When $r=0$, choose $z$ from $a,b$ of smaller valuation $s$ and
put $j=\nu(H)$. We have $s\le\nu(2)\le1$ since $a+b=2\sqrt U$.
Also $2s\le j$ and $z^2/H$ is $x$ or $1/x$.
As $\nu(\mathcal Dz)\ge-\nu(2)$ we get
$\nu(\mathcal D(z^2))\ge s$. If $j=0$, then $s=0$ and the inactive
choice with $L=0$ gives $-\delta/2$, as required. If $j>0$, then
$p\mid H$ and $p\le m$. Here $2s\le j$ and $s\le1$ give
$\nu(\mathcal D(z^2))\ge2s-1$. As $\nu(\mathcal D H)\ge j-1$,
the inactive choice applies with $L=1$, also after inversion.
The local value including $2s/3$ is at least
\[
 2s/3-\delta/2+\min(0,(j-2s)/3-1)\ \ge\ -2/3-\delta/2 .
\]
This suffices since $\alpha>1/6$.

Summing in \eqref{sg-glob} and using
$\log(UV)=2\log U-\log(U/V)$ gives \eqref{pairsharp}.
\end{proof}

\noindent\textit{Use of artificial intelligence.}
OpenAI's ChatGPT and Codex were used extensively in developing the mathematical arguments, searching the literature, and testing the verification programs.

\end{document}